\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  english,
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\ifLuaTeX
\usepackage[bidi=basic,shorthands=off]{babel}
\else
\usepackage[bidi=default,shorthands=off]{babel}
\fi
\ifLuaTeX
  \usepackage{selnolig} 
\fi
\usepackage{alltt}
\AtBeginDocument{\hypersetup{pdftitle={Polylogarithmic Descent for Almost All Collatz Orbits in Natural Density},pdfauthor={Idris Ali Shaik}}}
\makeatletter
\define@key{Gin}{alt}{}
\makeatother
\usepackage{newunicodechar}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{ᶠ}{\ensuremath{{}^{f}}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\AtBeginDocument{\renewcommand{\setminus}{\mathbin{\backslash}}}
\AtBeginDocument{\urlstyle{tt}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  pdflang={en},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\begin{document}

{\setlength{\parskip}{2pt}

\section{Polylogarithmic Descent for Almost All Collatz Orbits in
Natural
Density}\label{polylogarithmic-descent-for-almost-all-collatz-orbits-in-natural-density}

\textbf{Idris Ali Shaik}

Independent researcher, Dubai, United Arab Emirates

\textbf{Email:} shaikidris@apache.org

\textbf{ORCID:}
\href{https://orcid.org/0009-0009-9699-9712}{0009-0009-9699-9712}

\textbf{Date:} 4 October 2026

\textbf{Version:} 4.0.2

\textbf{Preprint DOI:}
\href{https://doi.org/10.5281/zenodo.23132901}{10.5281/zenodo.23132901}

\textbf{2020 Mathematics Subject Classification:} Primary 11B83;
Secondary 37P99, 60G40

\textbf{Keywords:} Collatz map, almost all Collatz orbits, natural
density, first passage, stopping time, parity vectors, polylogarithmic
descent

}

\subsection{Abstract}\label{abstract}

Korec proved that, for each fixed \(\theta>\log 3/\log 4\), almost every
positive integer \(n\) has a Collatz iterate below \(n^\theta\) in
natural density. Tao proved descent below every prescribed diverging
threshold in logarithmic density. We obtain polylogarithmic descent in
ordinary natural density within logarithmically many steps, with bounds
on the preceding orbit values.

The shortcut map \(T\) sends even \(n\) to \(n/2\) and odd \(n\) to
\((3n+1)/2\). The unaccelerated map \(\operatorname{Col}\) sends even
\(n\) to \(n/2\) and odd \(n\) to \(3n+1\). For any prescribed positive
function \(f(n)\to\infty\), however slowly, we prove that almost every
positive integer \(n\), in natural density, has nonnegative integers
\(k=k(n)\) and \(\ell=\ell(n)\) satisfying \[
T^k(n)=\operatorname{Col}^{\ell}(n)
<(\log n)^{A_{\rm FP}}f(n),
\] where \(A_{\rm FP}\approx9.9911\) is an explicit exponent. The
shortcut time is \(k=c_*\log n+O_f(\sqrt{\log n\,\log\log n})\), where
\(c_*=2/\log(4/3)\). The leading time \(c_*\log n\) is predicted by the
average logarithmic contraction of the equally weighted multipliers
\(1/2\) and \(3/2\). The unaccelerated time is
\(\ell=\tfrac32c_*\log n+O_f(\sqrt{\log n\,\log\log n})\). Both orbits
are bounded by \(nf(n)\) up to their respective times.

For each fixed \(A>A_{\rm FP}\), put \(q=A/(2A_{\rm FP})-\tfrac12\). For
sufficiently large \(X\), all but at most \(C_A X/(\log X)^q\) integers
\(n\le X\) satisfy the same conclusions with target \((\log n)^A\) and
bound \(n(\log n)^q\) on both orbits. The constant \(C_A\) and the
time-error constants depend only on \(A\).

The proof counts finite parity sequences exactly and follows first
passages through decreasing thresholds. We count later failures among
the original starting values, without assuming that values reached after
a descent are uniformly distributed. For starting values
\(2^M\le n<2^{M+1}\), only \(O(\sqrt{M\log M})\) cumulative passage
times need to be counted at each threshold. A finite random-walk
survival estimate supplies the additional saving needed at the critical
exponent.

Density-one descent below a fixed multiple of \((\log n)^{A_{\rm FP}}\)
is not established, and the pointwise Collatz conjecture remains open.
The theorem for arbitrary \(f\) is formalized in Lean 4 with Mathlib and
registered as PALOMAR-2026-08-26-000005, version 4.

\subsection{1. Introduction and main
results}\label{introduction-and-main-results}

We study how far a Collatz orbit descends for almost every starting
value, how long this takes, and how large the preceding orbit values can
be. The main result reaches a polylogarithmic value in ordinary natural
density. It gives two-sided time estimates for both Collatz maps and a
prescribed bound on all orbit values up to those times.

The shortcut map \(T\) sends even \(n\) to \(n/2\) and odd \(n\) to
\((3n+1)/2\). The unaccelerated map \(\operatorname{Col}\) sends even
\(n\) to \(n/2\) and odd \(n\) to \(3n+1\). We use
\(\mathbb N=\{1,2,\ldots\}\), write \(\log\) for the natural logarithm
and \(\log_2\) for the base-two logarithm, and put
\(T_{\min}(n)=\min_{j\ge0}T^j(n)\). A set \(S\subseteq\mathbb N\) has
natural density one if \(\#(S\cap[1,X])/X\to1\).

Let \(H_2(p)=-p\log_2p-(1-p)\log_2(1-p)\) be binary entropy and put \[
p_*=\log_3 2,\qquad
\kappa_*=1-H_2(p_*),\qquad
A_{\rm FP}=\frac1{2\kappa_*}\approx9.9911,\qquad
c_*=\frac2{\log(4/3)}\approx6.9521.
\tag{1.1}\label{eq:1-2}
\]

\subsubsection{Theorem 1.1 (polylogarithmic
descent)}\label{thm-main-descent}

Let \(U,R:\mathbb N\to(0,\infty)\) be prescribed functions tending to
infinity. There are a set \(S\) of natural density one and constants
\(K,n_0>0\), depending only on \(U\) and \(R\), such that for every
\(n\in S\) with \(n\ge n_0\), there are nonnegative integers \(k=k(n)\)
and \(\ell=\ell(n)\) satisfying \[
T^k(n)=\operatorname{Col}^{\ell}(n)<(\log n)^{A_{\rm FP}}U(n),
\] \[
|k-c_*\log n|+
\left|\ell-\tfrac32c_*\log n\right|
\le K\sqrt{\log n\,\log\log n},
\] and \[
\max_{0\le j\le k}T^j(n)\le nR(n),\qquad
\max_{0\le i\le\ell}\operatorname{Col}^i(n)\le nR(n).
\] Neither function is required to be monotone.

The abstract uses one function \(f\), with \(U=R=f\). Conversely, the
choice \(f(n)=\min\{U(n),R(n)\}\) gives the independent bounds above.
The proof constructs a value below \(n\) for sufficiently large \(n\),
even when the prescribed target is larger than \(n\). A fixed multiple
of \((\log n)^{A_{\rm FP}}\) is not covered by this theorem.

The fixed-exponent case has an explicit bound on the number of
exceptions.

\subsubsection{Corollary 1.2 (quantitative fixed-exponent
descent)}\label{cor-main-exceptional-rate}

For every fixed \(A>A_{\rm FP}\), put \(q=\kappa_*A-1/2>0\). There are
constants \(C_A,K_A,n_A>0\) such that, for every sufficiently large
\(X\), all but at most \(C_A X/(\log X)^q\) integers \(1\le n\le X\)
have \(n\ge n_A\) and nonnegative integers \(k,\ell\) satisfying \[
T^k(n)=\operatorname{Col}^{\ell}(n)<(\log n)^A,
\] \[
|k-c_*\log n|+
\left|\ell-\tfrac32c_*\log n\right|
\le K_A\sqrt{\log n\,\log\log n},
\] \[
\max_{0\le j\le k}T^j(n)\le n(\log n)^q,\qquad
\max_{0\le i\le\ell}\operatorname{Col}^i(n)\le n(\log n)^q.
\] The constants depend only on \(A\).

The count concerns failure to satisfy these conditions together. Its
order is sharp for this joint conclusion: the height bound itself forces
at least a constant times \(X/(\log X)^q\) exceptions, as shown in
\hyperref[cor-joint-rate-sharpness]{Proposition 7.1}. This is not a
lower bound for failure to descend when no height bound is imposed.

The two results follow directly from the shell estimate in
\hyperref[prop-rank-buffer]{Proposition 6.4}. Their proofs are given at
the end of Section 6.

\subsubsection{Relation to earlier
results}\label{relation-to-earlier-results}

Terras \hyperref[ref-terras]{{[}11{]}},
\hyperref[ref-terras-density]{{[}12{]}} and Everett
\hyperref[ref-everett]{{[}2{]}} proved that almost every starting value
eventually falls below its initial value. Korec
\hyperref[ref-korec]{{[}5{]}} obtained descent below \(n^\theta\) in
natural density for every fixed \(\theta>\log 3/\log 4\). Inselmann
\hyperref[ref-inselmann]{{[}3{]}} obtains every fixed power
\(n^\varepsilon\), with shortcut time \(\lfloor c_*\log n\rfloor\). His
Theorems 1.1 and 1.9 also bound the shortcut and unaccelerated orbits
throughout the stated time interval. For each fixed \(\varepsilon>0\),
his Theorem 2.18 supplies a power-saving exceptional count
\(O_\varepsilon(X^{1-d_\varepsilon})\) for some \(d_\varepsilon>0\).

Tao \hyperref[ref-tao]{{[}10{]}} proves descent below every prescribed
diverging threshold in logarithmic density. The preprints of Allikvere
\hyperref[ref-allikvere]{{[}14{]}} and Mazur
\hyperref[ref-mazur]{{[}15{]}} state descent below every such threshold
in natural density. Their stated unaccelerated times are eventually less
than \(12\log n\) and \(436\log n\), respectively.

We give a proof using finite parity words and first passages. For
polylogarithmic targets, it gives explicit exceptional counts and
two-sided estimates of both times. The bound on the preceding orbits can
be prescribed independently. We do not claim descent below an arbitrary
diverging absolute threshold.

Their quantitative fixed-target statements concern a different event.
For a threshold \(N_0\ge2\), Allikvere's Theorem 1.3 bounds the
proportion of odd inputs up to \(X\) that fail to reach \(N_0\) within
the stated Syracuse time by \(O((\log N_0)^{-1/29}+X^{-1/2000})\).
Mazur's Theorem 1.2 gives \(O_d((\log N_0)^{-d})\) for each
\(0<d<5/143\). A Syracuse step sends odd \(n\) to
\((3n+1)/2^{\nu_2(3n+1)}\), where \(\nu_2(m)\) is the exponent of \(2\)
dividing \(m\). These statements do not assert the two-sided times and
prescribed height bounds of Theorem 1.1.

The earlier endpoint-transport result
\hyperref[ref-endpoint-v1]{{[}9{]}} concerns a stretched-logarithmic
target; the proof here is independent of it. For surveys and
complementary approaches, see \hyperref[ref-crandall]{{[}1{]}},
\hyperref[ref-krasikov-lagarias]{{[}6{]}},
\hyperref[ref-lagarias]{{[}7{]}}, and
\hyperref[ref-wirsching]{{[}13{]}}.

\subsubsection{The main estimate and its
proof}\label{the-main-estimate-and-its-proof}

The constant \(c_*\) is the reciprocal of the mean logarithmic decrease
of the equally weighted multipliers \(1/2\) and \(3/2\). Put \[
a_0=\frac{\log_2 3}{2},
\qquad c_*^{-1}=(1-a_0)\log2=\tfrac12\log(4/3).
\tag{1.2}\label{eq:1-1}
\] For the drift heuristics, see
\hyperref[ref-kontorovich-lagarias]{{[}4{]}} and
\hyperref[ref-lagarias-weiss]{{[}8{]}}.

The obstacle is repeating a descent estimate. Values reached after one
descent need not be uniformly distributed. We count the starting values
whose orbits first enter a specified set, then repeat this argument
along decreasing thresholds. Every later passage is still a first
passage of the original orbit. This also keeps track of the additive
terms in the Collatz map.

Let \(I_M=[2^M,2^{M+1})\cap\mathbb N\) be the \(M\)-th dyadic shell. For
a final threshold \(2^L\), with \(L\asymp\log M\), and an orbit bound
\(nR_M\), where \(R_M\ge4\), the principal estimate in
\hyperref[prop-rank-buffer]{Proposition 6.4} bounds the exceptional
proportion by \[
C\left(
\sqrt{\frac{(M+2)\log(M+2)}{L+1}}\,2^{-\kappa_*L}
+(M+2)^{-N}+R_M^{-1}
\right).
\] Here \(N>0\) is fixed. The constant depends on \(N\) and the fixed
upper and lower bounds for \(L/\log(M+2)\). It is uniform in \(L\) and
\(R_M\) subject to those bounds.

Three estimates produce the first term. Prefix bounds leave only
\(O(\sqrt{M\log M})\) possible cumulative passage times to each
threshold. Reversing a passage contributes a factor of order \(L\). A
finite random-walk survival estimate contributes
\(O(L^{-3/2}2^{-\kappa_*L})\). When \(L\sim A\log_2M\), their product
has order \(M^{-(\kappa_*A-1/2)}\). This explains both
\(A_{\rm FP}=1/(2\kappa_*)\) and the exponent \(q\) in Corollary 1.2. At
the critical exponent, every divergent factor is allowed, but a fixed
factor is not established.

Sections 2--3 establish the parity identities and bounds on one orbit
block. Sections 4--5 count first passages through decreasing thresholds.
Section 6 combines these estimates with the finite survival estimate in
Appendix A and proves Theorem 1.1 and Corollary 1.2. Section 7 proves
the matching lower bound forced by the orbit bound.

Theorem 1.1 is formalized in Lean 4 with Mathlib and registered as
PALOMAR-2026-08-26-000005, version 4
\hyperref[ref-palomar-v4]{{[}17{]}}.
\hyperref[lean-formalization]{Section 8} specifies the formalization
scope. The use of AI assistance is described in the
\hyperref[research-and-software-disclosure]{research disclosure}.

\subsection{2. Density, parity, and affine
iterates}\label{density-parity-and-affine-iterates}

The argument uses three common tools: a shell-to-prefix summation rule,
exact parity coding on each dyadic shell, and an affine formula for the
iterate. This section establishes all three before they are used. Lemma
2.1 converts shell exceptional estimates into global natural-density
bounds. Proposition 2.2 makes parity words exactly uniform on a complete
shell, supplying the counting law used in Sections 3 and 6. Proposition
2.3 separates each iterate into its multiplicative term and affine
correction, which is used to bound every iterate in Section 3.

A dyadic threshold is a value \(2^q\). A first passage is the first time
the orbit is at or below that value. A block is the orbit segment up to
such a crossing; successive blocks start at the values reached by the
preceding crossings. The shell rank of \(n\) is
\(\lfloor\log_2n\rfloor\). The times \(k\) and \(\ell\) count shortcut
and unaccelerated steps, respectively. If \(s_h\) is the number of odd
states in the first \(h\) shortcut steps, the same value is reached
after \(h+s_h\) unaccelerated steps.

For an exceptional set \(E\subseteq\mathbb N\), shell estimates imply
the following bounds for the whole initial interval.

\subsubsection{Lemma 2.1 (dyadic summation)}\label{lem-dyadic-sum}

Suppose that \(e_M\ge0\) and \[
\#(E\cap I_M)\le e_M2^M
\tag{2.1}\label{eq:2-shell-count}
\] for all sufficiently large \(M\). If \(e_M\to0\), then \(E\) has
natural density zero. If, for some fixed \(q>0\), one has
\(e_M=O(M^{-q})\), then \[
\#(E\cap[1,X])=O\!\left(\frac{X}{(\log X)^q}\right).
\tag{2.2}\label{eq:2-prefix-count}
\]

\paragraph{Proof}\label{proof}

Fix \(\epsilon>0\) and choose \(M_0\) so that \(e_M\le\epsilon\) for
\(M\ge M_0\). If \(2^J\le X<2^{J+1}\), these shells contribute at most
\(\epsilon\sum_{M=M_0}^J2^M\le2\epsilon X\). The earlier shells contain
a fixed finite number of integers. Divide by \(X\), then let
\(\epsilon\downarrow0\), to obtain the qualitative assertion.

For the quantitative assertion, the shells with \(M<\lfloor J/2\rfloor\)
contain fewer than \(2^{J/2}\le\sqrt X\) integers. On every remaining
shell, \(e_M\ll J^{-q}\), so their total contribution is \(O(XJ^{-q})\).
Since \(J\asymp\log X\) and \(\sqrt X=o(X/(\log X)^q)\), this proves
\eqref{eq:2-prefix-count}. \(\square\)

For \(n\geq1\), define \[
p_i(n)=\mathbf1_{\{T^i(n)\ \mathrm{odd}\}},
\qquad
s_k(n)=\sum_{i=0}^{k-1}p_i(n).
\tag{2.3}\label{eq:2-4}
\]

The exact parity coding below is classical in the stopping-time
literature; see, for example, Terras \hyperref[ref-terras]{{[}11{]}}.
Its short proof is included because no external result is needed by the
argument.

\subsubsection{Proposition 2.2 (parity-vector
bijection)}\label{prop-parity-code}

For every \(M\geq0\), \[
n\bmod2^M
\longmapsto
(p_0(n),\ldots,p_{M-1}(n))
\tag{2.4}\label{eq:2-5}
\] is a bijection from \(\mathbb Z/2^M\mathbb Z\) to \(\{0,1\}^M\).

\paragraph{Proof}\label{proof-1}

The relation \[
n\equiv n'\pmod{2^{k+1}}
\quad\Longrightarrow\quad
T(n)\equiv T(n')\pmod{2^k}
\] shows inductively that the first \(M\) parity bits depend only on
\(n\bmod2^M\). For the converse, induct on the word length. Suppose the
first bit is \(e\), and use the induction hypothesis to recover the
residue \(m=T(n)\bmod2^k\) from the remaining \(k\) bits. If \(e=0\),
the unique compatible residue is \[
n\equiv2m\pmod{2^{k+1}}.
\] If \(e=1\), it is \[
n\equiv(2m-1)3^{-1}\pmod{2^{k+1}},
\] where \(3\) is a unit modulo \(2^{k+1}\). The first residue is even,
the second is odd, and in either case applying \(T\) recovers
\(m\bmod2^k\). Thus every word has exactly one preimage residue.
\(\square\)

Consequently, as \(n\) ranges over the complete shell \(I_M\), its
length- \(M\) parity word is exactly uniform on \(\{0,1\}^M\).

\subsubsection{Proposition 2.3 (exact affine
iterate)}\label{prop-affine-iterate}

For every \(n\geq1\) and \(k\geq0\), \[
T^k(n)
=
\frac{3^{s_k(n)}}{2^k}n
+
\sum_{i=0}^{k-1}
\frac{p_i(n)3^{s_k(n)-s_{i+1}(n)}}{2^{k-i}}.
\tag{2.5}\label{eq:2-6}
\]

\paragraph{Proof}\label{proof-2}

The assertion is trivial at \(k=0\). Passing from \(k\) to \(k+1\), an
even letter divides every existing term by two. An odd letter multiplies
every existing term by \(3/2\) and adds \(1/2\). This is exactly the
displayed update. \(\square\)

\subsection{3. Parity-prefix bounds on an orbit
block}\label{parity-prefix-bounds-on-an-orbit-block}

The parity bijection identifies a complete dyadic shell with the Boolean
cube. We now discard the sparse words whose prefixes deviate too far
from their mean. The resulting bounds hold at every step of the block
and will guarantee the first passages used later.

For a parity word of length \(M\), put \[
Y_k=2s_k-k,
\qquad
H_M=\max_{0\leq k\leq M}\left|s_k-\frac k2\right|
=\frac12\max_{0\leq k\leq M}|Y_k|.
\tag{3.1}\label{eq:3-1}
\]

For \(0<p,q<1\), write \[
D(p\|q)=p\log\frac pq+(1-p)\log\frac{1-p}{1-q}
\] for binary relative entropy. For \(0\le t<1/2\), put \[
\mathcal I(t)
=D\!\left(\frac12+t\,\middle\|\,\frac12\right)
=\left(\frac12+t\right)\log(1+2t)
+\left(\frac12-t\right)\log(1-2t).
\tag{3.2}\label{eq:3-2}
\]

\subsubsection{Lemma 3.1 (maximal deviation of parity
prefixes)}\label{lem-entropy-barrier}

If \(M\ge1\) and \(0\le h<M/2\), then \[
2^{-M}\#\{w\in\{0,1\}^M:H_M(w)>h\}
\leq2\exp\!\left(-M\mathcal I(h/M)\right).
\tag{3.3}\label{eq:3-3}
\] In particular, the right side is at most \(2\exp(-2h^2/M)\).

\paragraph{Proof}\label{proof-3}

Fix \(\theta>0\) and stop the Boolean tree at the first prefix \(u\)
with \(|Y(u)|>2h\). For a frontier node of depth \(k\), set \[
\Phi_\theta(u)
=2^{-k}\cosh(\theta Y(u))(\cosh\theta)^{M-k}.
\] The identity \[
\cosh(\theta(y-1))+\cosh(\theta(y+1))
=2\cosh(\theta y)\cosh\theta
\] shows that replacing an unexpanded node by its two children preserves
the total potential. The frontier formed by first-crossing prefixes and
noncrossing depth-\(M\) words therefore has total \((\cosh\theta)^M\).
Each crossing prefix contributes at least \(2^{-|u|}\cosh(2\theta h)\),
whence \[
\Pr(H_M>h)
\le2\exp(M\log\cosh\theta-2\theta h).
\tag{3.4}\label{eq:3-4}
\] Take \(u=2h/M\) and \(\theta=\operatorname{arctanh}u\). The
elementary Legendre identity \[
u\theta-\log\cosh\theta
=D\!\left(\frac{1+u}{2}\,\middle\|\,\frac12\right)
=\mathcal I(h/M)
\] proves \eqref{eq:3-3}. Pinsker's inequality in this binary case, or
the direct convexity estimate \(\mathcal I(t)\ge2t^2\), gives the
quadratic assertion.

\(\square\)

Set \[
\rho:=\frac{\sqrt3}{2}=2^{a_0-1}.
\] Define \[
r_k(n)=
\sum_{i=0}^{k-1}
\frac{p_i(n)}{3^{s_{i+1}(n)}2^{k-i}},
\qquad
d_k=s_k-\frac k2.
\tag{3.5}\label{eq:3-5}
\] By \hyperref[prop-affine-iterate]{Proposition 2.3}, \[
T^k(n)
=\rho^k n3^{d_k}
+(r_k(n)3^{k/2})3^{d_k}.
\tag{3.6}\label{eq:3-6}
\]

\subsubsection{Lemma 3.2 (uniform affine
correction)}\label{lem-affine-correction}

If \(H_M\leq h\), then for every \(1\leq k\leq M\), \[
r_k(n)3^{k/2}
\leq
(2+\sqrt3)\left(1-\rho^k\right)3^h
<(2+\sqrt3)3^h.
\tag{3.7}\label{eq:3-7}
\]

\paragraph{Proof}\label{proof-4}

For \(0\leq i<k\), the barrier gives \(s_{i+1}\geq(i+1)/2-h\). Hence \[
r_k3^{k/2}
\leq
3^h\sum_{i=0}^{k-1}\frac{3^{(k-i-1)/2}}{2^{k-i}}
=\frac{3^h}{2}\sum_{j=0}^{k-1}\rho^j,
\] which is \eqref{eq:3-7}. \(\square\)

For \(0<\eta\leq1\), let \(W_\eta\) be the set of integers \(n\) such
that \[
\rho^k n^{1-\eta}
\leq T^k(n)\leq
\rho^k n^{1+\eta}
\qquad
(0\leq k\leq\lfloor\log_2n\rfloor).
\tag{3.8}\label{eq:3-8}
\]

Put \[
c_0=\frac1{2(\log_2 3)^2},
\qquad
C_0=2e^{4c_0}.
\] The following estimate is uniform in the tolerance: \[
\frac{\#(I_m\setminus W_t)}{2^m}
\le C_0e^{-c_0t^2m}
\qquad(0<t\le1).
\tag{3.9}\label{eq:6-8d}
\]

\paragraph{Proof}\label{proof-5}

When \(m\ge4\) and \(tm\ge2\), apply
\hyperref[lem-entropy-barrier]{Lemma 3.1} at height \[
h=\frac{tm}{2\log_2 3},
\qquad 3^h=2^{tm/2}.
\] Here \(h<m/2\), since \(t\le1<\log_2 3\), so the height is in the
range of \hyperref[lem-entropy-barrier]{Lemma 3.1}. If \(H_m\le h\),
then \(|d_k|\le h\) for every \(k\le m\). Since \(n\ge2^m\), \[
3^{-h}=2^{-tm/2}\ge n^{-t},
\qquad
3^h=2^{tm/2}\le2^{-tm/2}n^t.
\] Thus the multiplicative term in \eqref{eq:3-6} lies above
\(\rho^kn^{1-t}\) and below \(2^{-tm/2}\rho^kn^{1+t}\). The unused
difference from the upper bound is at least \[
\left(1-2^{-tm/2}\right)\rho^m2^{(1+t)m}
\ge\frac12\,2^{(a_0+t)m}.
\] Meanwhile \hyperref[lem-affine-correction]{Lemma 3.2} and
\(d_k\le h\) bound the additive term in \eqref{eq:3-6} by \[
(2+\sqrt3)3^{2h}=(2+\sqrt3)2^{tm}.
\] For \(m\ge4\), this is at most the displayed slack because
\(2^{a_0m}/2\ge2^{4a_0}/2=9/2>2+\sqrt3\). Hence for \(n\in I_m\),
\(H_m(n)\le h\) implies \(n\in W_t\), or equivalently
\(I_m\setminus W_t\subseteq\{x\in I_m:H_m(x)>h\}\). By
\hyperref[prop-parity-code]{Proposition 2.2},
\hyperref[lem-entropy-barrier]{Lemma 3.1}, and \(\mathcal I(u)\ge2u^2\),
the complementary proportion is at most \[
2\exp\!\left(-\frac{t^2m}{2(\log_2 3)^2}\right)
=2e^{-c_0t^2m}.
\] When \(m<4\) or \(tm<2\), \(t^2m\le4\), so the trivial shell bound is
absorbed by \(C_0=2e^{4c_0}\). Thus \eqref{eq:6-8d} is uniform in \(t\).
\(\square\)

\subsection{4. Counting first-passage
preimages}\label{counting-first-passage-preimages}

The barrier identifies a sparse set of bad orbit values. To count the
starting values whose orbits reach such values, we reverse their first
passage to a lower threshold. The estimate below bounds the number
reaching any specified subset of the crossing interval.

For real \(Y>1\), define \[
\tau_Y(n)=\min\{h\geq0:T^h(n)\leq Y\}
\tag{4.1}\label{eq:4-1}
\] when the set is nonempty.

\subsubsection{Lemma 4.1 (first-passage band and reverse
product)}\label{lem-first-passage}

Let \(1<Y<2^M\), let \(n\in I_M\), and suppose \(\tau_Y(n)=h\geq1\).
Write \(x_j=T^j(n)\), \(y=x_h\), and let \(s\) be the number of odd
values among \(x_0,\ldots,x_{h-1}\). Then \[
\frac Y2<y\leq Y
\tag{4.2}\label{eq:4-2}
\] and \[
n=
\frac{2^hy}{3^s}
\prod_{\substack{0\leq j<h\\x_j\ \mathrm{odd}}}
\left(1-\frac1{2x_{j+1}}\right).
\tag{4.3}\label{eq:4-3}
\] Consequently, whenever \(h<2Y\), \[
\left(1-\frac h{2Y}\right)\frac{2^hy}{3^s}
\leq n\leq\frac{2^hy}{3^s}.
\tag{4.4}\label{eq:4-4}
\]

\paragraph{Proof}\label{proof-6}

The final crossing cannot be odd: otherwise
\(x_h=(3x_{h-1}+1)/2>x_{h-1}>Y\). Hence \(x_{h-1}=2y\), proving
\eqref{eq:4-2}. Reversing an even step gives \(x_j=2x_{j+1}\), while
reversing an odd step gives \[
x_j=\frac{2x_{j+1}-1}{3}
=\frac23x_{j+1}\left(1-\frac1{2x_{j+1}}\right).
\] Multiplication proves \eqref{eq:4-3}. Every odd factor occurs before
the final crossing, so its following state is greater than \(Y\).
Therefore \(\prod_i(1-u_i)\geq1-\sum_i u_i\) gives a lower product bound
\(1-s/(2Y)\geq1-h/(2Y)\); the upper bound is one. \(\square\)

Write the reverse product in \eqref{eq:4-3} as \(\prod_{j<h}(1-u_j)\),
where \[
u_j(n)=
\begin{cases}
\dfrac1{2T^{j+1}(n)},&T^j(n)\text{ odd},\\[2mm]
0,&T^j(n)\text{ even},
\end{cases}
\qquad
E_Y(n)=Y\sum_{j=0}^{h-1}u_j(n).
\tag{4.5}\label{eq:4-5}
\] The factor \(Y\) records the additive reverse loss at the target
scale: \(E_Y/Y\) is an additive upper bound for the defect of the
reverse product. It also makes concatenation compatible with changing
thresholds. If a segment is measured locally at \(Y'\geq Y\), then its
contribution after rescaling to the final threshold \(Y\) is exactly
\(Y/Y'\) times its local contribution to \(E_{Y'}\). Thus segment losses
add after rescaling, which is the coordinate used below to bound the
total loss along a decreasing threshold chain. The elementary product
inequality gives \[
1-\frac{E_Y(n)}Y
\le\prod_{j=0}^{h-1}(1-u_j(n))\le1.
\tag{4.6}\label{eq:4-6}
\]

\subsubsection{Lemma 4.2 (starting values reaching one value at a fixed
time)}\label{lem-loss-filtered-fibers}

Let \(D\ge0\), and suppose \[
\frac DY\le\frac13.
\tag{4.7}\label{eq:4-7}
\] For a fixed pair \((h,y)\), the number of starting values
\(n\in I_M\) satisfying \[
\tau_Y(n)=h,
\qquad
T^h(n)=y,
\qquad
E_Y(n)\le D
\] is at most \[
1+3D\frac{2^M}{Y}.
\tag{4.8}\label{eq:4-8}
\]

\paragraph{Proof}\label{proof-7}

Put \(P(n)=\prod_{j<h}(1-u_j(n))\). By
\hyperref[lem-first-passage]{Lemma 4.1}, if two such starting values had
odd counts \(s_1<s_2\), put \(A_i=2^hy/3^{s_i}\). Then \(A_1\ge3A_2\),
while \eqref{eq:4-3} and \eqref{eq:4-6} give \[
n_1=A_1P(n_1)
\ge3A_2\left(1-\frac DY\right)
\ge2A_2\ge2n_2.
\] This is impossible in the half-open shell \(I_M\). The argument uses
only positive products and introduces no division by a reverse product.
Fix the common odd count and put \(A=2^hy/3^s\). All such starting
values lie in \([(1-D/Y)A,A]\). Nonemptiness, \eqref{eq:4-7}, and
\(n<2^{M+1}\) imply \(A<(3/2)2^{M+1}\), so this interval has length at
most \[
3D\frac{2^M}{Y}.
\] Any additional congruence or residue restriction can only reduce the
number of starting values in this interval. This proves \eqref{eq:4-8}.
\(\square\)

\subsubsection{Proposition 4.3 (starting values reaching a specified
set)}\label{prop-loss-transport}

Put \(J_Y=(Y/2,Y]\cap\mathbb N\). Let \(1<Y<2^M\) and
\(H\in\mathbb Z_{\ge0}\). Under \eqref{eq:4-7}, every \(B\subseteq J_Y\)
satisfies the exact bound \[
\#\left\{n\in I_M:
\begin{array}{l}
\tau_Y(n)\le H,\quad
T^{\tau_Y(n)}(n)\in B,\\
E_Y(n)\le D
\end{array}
\right\}
\le
H\left(1+3D\frac{2^M}{Y}\right)|B|.
\tag{4.9}\label{eq:4-9}
\] Consequently, \[
\#\left\{n\in I_M:
\begin{array}{l}
\tau_Y(n)\le H,\quad
T^{\tau_Y(n)}(n)\in B,\\
E_Y(n)\le D
\end{array}
\right\}
\le
H(1+3D)\frac{2^M}{Y}|B|.
\tag{4.10}\label{eq:4-10}
\] The estimate remains valid when the starting values are restricted to
any subset.

\paragraph{Proof}\label{proof-8}

Since \(Y<2^M\), every passage time is positive. Sum
\hyperref[lem-loss-filtered-fibers]{Lemma 4.2} over the at most \(H|B|\)
pairs to obtain \eqref{eq:4-9}. The contribution \(H|B|\) is at most
\(H(2^M/Y)|B|\), which gives \eqref{eq:4-10}. \(\square\)

\subsection{5. Decreasing thresholds and accumulated reverse
loss}\label{decreasing-thresholds-and-accumulated-reverse-loss}

To apply Section 4 repeatedly, we need to identify each successive
crossing as a first passage of the original orbit. We also need a bound
on its reverse product that depends on the final threshold, rather than
on the full elapsed time. The following two lemmas provide these facts.

Consider a finite sequence of thresholds with strictly decreasing
integer exponents \(q_0>\cdots>q_i\ge1\). Set \(n_0=n\), \(t_0=0\), and
suppose that \(n_j>2^{q_j}\) and the first-passage time
\(h_j=\tau_{2^{q_j}}(n_j)\) exists. Define \[
n_{j+1}=T^{h_j}(n_j),\qquad t_{j+1}=t_j+h_j.
\tag{5.1}\label{eq:5-chain}
\]

\subsubsection{Lemma 5.1 (successive crossings are direct first
passages)}\label{lem-nested-passage}

For every block in this sequence, \[
t_{j+1}=\tau_{2^{q_j}}(n),\qquad
n_{j+1}=T^{\tau_{2^{q_j}}(n)}(n).
\tag{5.2}\label{eq:5-direct}
\]

\paragraph{Proof}\label{proof-9}

The assertion is the definition for \(j=0\). Inductively, every state
before \(t_j\) exceeds the preceding threshold and therefore also the
smaller threshold \(2^{q_j}\). The orbit from \(n_j\) stays above
\(2^{q_j}\) until its local first-passage time \(h_j\). Thus \(t_j+h_j\)
is the original orbit's first crossing of that threshold. \(\square\)

\subsubsection{Lemma 5.2 (reverse loss along decreasing
thresholds)}\label{lem-rank-loss}

Suppose that, for a fixed \(r_*>0\), every block has duration
\(h_j\le m_j\), where \(m_j=\lfloor\log_2 n_j\rfloor\), and
\(q_j+1>r_*m_j\). Then the direct first passage to the final threshold
satisfies \[
E_{2^{q_i}}(n)<\frac{q_i+2}{r_*}.
\tag{5.3}\label{eq:5-loss}
\]

\paragraph{Proof}\label{proof-10}

The final step of each block is even. Every state following an odd step
in block \(j\) therefore exceeds \(2^{q_j}\), and each corresponding
reverse-product decrement is less than \(2^{-q_j-1}\). Expressing all
decrements at the final scale \(2^{q_i}\) gives \[
E_{2^{q_i}}(n)
<\frac12\sum_{j\le i}m_j2^{q_i-q_j}
<\frac1{2r_*}\sum_{j\le i}(q_j+1)2^{q_i-q_j}.
\] The exponents \(q_j\) are distinct and at least \(q_i\). Hence this
last sum is at most \[
\frac1{2r_*}\sum_{d\ge0}(q_i+d+1)2^{-d}
=\frac{q_i+2}{r_*},
\] using \(\sum_{d\ge0}2^{-d}=\sum_{d\ge0}d2^{-d}=2\). \(\square\)

In Section 6, a block starting at a value in \(I_m\) lasts at most \(m\)
steps. Their threshold exponents satisfy the hypotheses of Lemma 5.2
with one fixed \(r_*\). No condition on the value reached at the final
crossing is needed to bound the reverse loss accumulated before it.

\subsection{6. Shrinking prefix bounds and compressed passage
times}\label{shrinking-prefix-bounds-and-compressed-passage-times}

Section 4 bounds the number of starting values whose first passage
reaches a specified set. Section 5 bounds the accumulated reverse loss.
To obtain a polylogarithmic target, we now bound the number of possible
passage times and the proportion that fail to cross the next threshold.
At large ranks, each descent reduces the rank by a fixed ratio.
Shrinking prefix tolerances then keep the sum of the time errors small.
Near the final rank, these tolerances no longer give the required
exceptional-count bound. We instead decrease the rank by a bounded
amount at each passage and use a finite survival estimate to count
failures to cross. The change occurs at a rank of order \(\log M\).
Proposition 6.4 combines the two estimates.

For each shell \(I_M\), prescribe an integer final threshold exponent
\(L_M\asymp\log M\). The choices yielding Theorem 1.1 and Corollary 1.2
are made after Proposition 6.4. The switch exponent \(S_M\) defined
below will be chosen so that \(L_M<S_M\) for all sufficiently large
\(M\).

\subsubsection{First passages at large shell
ranks}\label{first-passages-at-large-shell-ranks}

Fix parameters \[
a_0<r_{\rm hi}<1,
\qquad
0<\tau<r_{\rm hi}-a_0,
\tag{6.1}\label{eq:6-1}
\] and constants \(D_{\rm hi},C_{\rm sw}>0\). Put \[
S_M=\left\lceil C_{\rm sw}\log(M+2)\right\rceil,
\tag{6.2}\label{eq:6-2}
\] and, for a block starting in \(I_m\) with \(m\ge S_M\), use the
tolerance \[
\eta_{M,m}
=\min\left\{\tau,
D_{\rm hi}\sqrt{\frac{\log(M+2)}m}\right\}.
\tag{6.3}\label{eq:6-3}
\] Since \(\eta_{M,m}\le\tau<r_{\rm hi}-a_0\), membership in
\(W_{\eta_{M,m}}\) guarantees a crossing of
\(2^{\lfloor r_{\rm hi}m\rfloor}\) within \(m\) steps for all
sufficiently large \(m\). Indeed, \[
T^m(x)\le\rho^m x^{1+\eta_{M,m}}
<2^{(a_0+\tau)m+1+\tau}
\le2^{\lfloor r_{\rm hi}m\rfloor}.
\] Proposition 6.2 will estimate how many values fail this condition.

Fix \(M\), write \(S=S_M\), and define the initial exceptional set
\(\mathcal F^{\rm ini}_M=I_M\setminus W_{\eta_{M,M}}\). For
\(n\in I_M\setminus\mathcal F^{\rm ini}_M\), let \(n_0=n\), \(m_0=M\),
and \(H_0=0\). Define a finite sequence recursively. At each
\(n_i\in I_{m_i}\) with \(m_i\ge S\) and \(n_i\in W_{\eta_{M,m_i}}\),
put \[
q_i=\lfloor r_{\rm hi}m_i\rfloor,\qquad
h_i=\tau_{2^{q_i}}(n_i),\qquad
n_{i+1}=T^{h_i}(n_i),\qquad
H_{i+1}=H_i+h_i.
\tag{6.4}\label{eq:6-4}
\] The value \(n_{i+1}\) at the crossing is called the \emph{landing}.
An upper endpoint \(n_{i+1}=2^{q_i}\) ends this sequence. When
\(q_i\le S\), repeated halving reaches a shell below \(L_M\) in at most
\(S\) further steps. Every nonendpoint landing belongs to \(I_{q_i-1}\).
If \(q_i-1<S\), it is the initial value of the small-rank sequence
defined below. If \(q_i-1\ge S\), the recursion continues precisely when
\(n_{i+1}\in W_{\eta_{M,q_i-1}}\), with \(m_{i+1}=q_i-1\).

Let \(\mathcal F^{\rm hi}_M\) consist of those starting values in
\(I_M\setminus\mathcal F^{\rm ini}_M\) whose sequence ends at either an
upper endpoint with \(q_i>S\), or a nonendpoint landing outside
\(W_{\eta_{M,q_i-1}}\) with \(q_i-1\ge S\). Every earlier large-rank
value satisfies its prefix condition. Thus this set counts the first
failure along the sequence.

\subsubsection{Lemma 6.1 (possible passage times at large
ranks)}\label{lem-time-support}

There is a constant \(K>0\), depending only on the fixed parameters,
such that, for every shell \(I_M\) and every threshold rank \(q\)
reached by the sequence defined by \eqref{eq:6-4}, all cumulative
first-passage times to its landing band
\(J_{2^q}=(2^{q-1},2^q]\cap\mathbb N\) belong to a finite set
\(\mathcal H^{\rm hi}_{M,q}\) satisfying \[
\#\mathcal H^{\rm hi}_{M,q}
\le K\sqrt{(M+2)\log(M+2)}.
\tag{6.5}\label{eq:6-5}
\]

\paragraph{Proof}\label{proof-11}

Write \(g=1-a_0\). We bound each block's duration, then sum the errors
over the decreasing shell ranks.

Consider one high block satisfying this condition from the shell \(I_m\)
to threshold \(2^q\), and let \(h\) be its duration and
\(t=\eta_{M,m}\). The two bounds in \eqref{eq:3-8} and the first-passage
band give \[
(1-t)m-q
\le gh
<(1+t)(m+1)-q+1.
\tag{6.6}\label{eq:6-6}
\] Thus \[
\left|gh-(m-q)\right|\le tm+t+2.
\tag{6.7}\label{eq:6-6a}
\]

The next computation makes this telescoping explicit.

Suppose high blocks \(0,\ldots,j\) have been executed. Every landing
before the last starts another block and lies in
\((2^{q_i-1},2^{q_i}]\). By the endpoint convention above, a landing
equal to \(2^{q_i}\) terminates the chain: it is followed by
deterministic halving when \(q_i\le S\), and is a value contributing to
\(\mathcal F^{\rm hi}_M\) when \(q_i>S\). Thus no continuing block
starts at an upper endpoint. Each lies in the unique shell
\(I_{q_i-1}\), and therefore \[
m_{i+1}=q_i-1\qquad(0\le i<j).
\tag{6.8}\label{eq:6-6b}
\] This removes the apparent rank branching. In particular, \[
\sum_{i=0}^{j}(m_i-q_i)=M-q_j-j.
\tag{6.9}\label{eq:6-6c}
\] Summing \eqref{eq:6-6a}, using \eqref{eq:6-6c}, and paying one
additional unit per block to change the center from \(M-q_j-j\) to
\(M+1-q_j\), gives the following bound on cumulative time \[
\left|gH_{j+1}-\bigl((M+1)-q_j\bigr)\right|
\le
\sum_{i=0}^{j}(t_i m_i+t_i+3).
\tag{6.10}\label{eq:6-6d}
\]

For every block, \[
t_i m_i\le D_{\rm hi}\sqrt{m_i\log(M+2)},\qquad t_i\le\tau,
\] and \eqref{eq:6-6b} gives \(m_{i+1}\le r_{\rm hi}m_i\). The resulting
geometric square-root sum is \(O(\sqrt{M\log(M+2)})\), so the right side
of \eqref{eq:6-6d} has the same order.

For fixed \(M\) and \(q_j=q\), the center in \eqref{eq:6-6d} is fixed.
Consequently every feasible integer \(H_{j+1}\) lies in one interval of
length \(O(\sqrt{M\log(M+2)})\); counting its integer points proves
\eqref{eq:6-5}. No union over intermediate high-rank histories remains.
\(\square\)

The fixed-time, fixed-landing count also has the following
restricted-time form. If \(\mathcal H\) is any finite set of positive
times, \(B\subseteq J_Y\), and \(D_q\ge0\) satisfies \(D_q/Y\le1/3\),
then \[
\#\left\{n\in I_M:
\begin{array}{l}
\text{the first passage at or below }Y\text{ occurs at some }h\in\mathcal H,\\
T^h(n)\in B,\ E_Y(n)\le D_q
\end{array}\right\}
\le
\#\mathcal H\left(1+3D_q\frac{2^M}{Y}\right)\#B.
\tag{6.11}\label{eq:restricted-passage-count}
\] This is \hyperref[prop-loss-transport]{Proposition 4.3} summed only
over the declared times. No interval structure or density hypothesis on
\(\mathcal H\) is used.

\subsubsection{Proposition 6.2 (density of large-rank
failures)}\label{prop-shrinking-high-density}

Assume \[
\frac{D_{\rm hi}}{\sqrt{C_{\rm sw}}}\le\tau
\qquad\text{and}\qquad
1\le S_M\le M.
\] For a high threshold rank \(q\), define the complete landing-band
target \[
B^{\rm sh}_{M,S_M,q}
=\{2^q\}\cup
\left[
\bigl(I_{q-1}\cap J_{2^q}\bigr)
\setminus W_{\eta_{M,q-1}}
\right].
\] Then the cap in \eqref{eq:6-3} is inactive at every \(m\ge S_M\), and
\[
\eta_{M,m}^2m=D_{\rm hi}^2\log(M+2).
\tag{6.12}\label{eq:6-8a}
\] Moreover, \[
\frac{\#(I_M\setminus W_{\eta_{M,M}})}{2^M}
\le C_0(M+2)^{-c_0D_{\rm hi}^2},
\tag{6.13}\label{eq:6-8b}
\] and, for every \(q\) with \(S_M\le q-1\), \[
\frac{|B^{\rm sh}_{M,S_M,q}|}{2^q}
\le 2^{-q}+\frac{C_0}{2}(M+2)^{-c_0D_{\rm hi}^2}.
\tag{6.14}\label{eq:6-8c}
\]

\paragraph{Proof}\label{proof-12}

From \(m\ge S_M\ge C_{\rm sw}\log(M+2)\), \[
D_{\rm hi}\sqrt{\frac{\log(M+2)}m}
\le\frac{D_{\rm hi}}{\sqrt{C_{\rm sw}}}\le\tau.
\] This proves that the cap is inactive and gives \eqref{eq:6-8a}.

Apply \eqref{eq:6-8d} with \(t=\eta_{M,M}\) and use \eqref{eq:6-8a} to
obtain \eqref{eq:6-8b}.

For \(q\ge1\), the landing band \(J_{2^q}\) lies in \(I_{q-1}\) apart
from its single upper endpoint \(2^q\). Apply \eqref{eq:6-8d} in
\(I_{q-1}\), divide by \(2^q\), and use \eqref{eq:6-8a} at \(m=q-1\).
This gives \eqref{eq:6-8c}. \(\square\)

Consequently the initial exceptional set and every large-rank landing
target have a common density bound \[
d_{\rm hi}(M)
\ll (M+2)^{-p_{\rm hi}},
\qquad
p_{\rm hi}
=\min\{C_{\rm sw}\log2,c_0D_{\rm hi}^2\},
\tag{6.15}\label{eq:6-9}
\] where \(c_0>0\) is the fixed constant in the quadratic
prefix-deviation bound. The first term in the minimum pays for the
dyadic endpoint boundary at the switch.

\subsubsection{Critical timeout estimate at small shell
ranks}\label{critical-timeout-estimate-at-small-shell-ranks}

For a nonendpoint landing in a shell below \(S_M\), the construction
continues at smaller ranks. There the proof no longer imposes the
large-rank prefix condition. A failure to cross still gives information
about the orbit: every prefix of the actual parity word has kept the
orbit above the next threshold. The exact multiplicative recurrence
converts this into survival above a fixed logarithmic barrier. The
finite ballot estimate proved in \hyperref[app-finite-ballot]{Appendix
A} then gains a factor \(m^{-1}\) over the terminal-only binomial bound.

For a block starting in \(I_m\), success means that its first passage to
the next threshold occurs within \(m\) steps.

Let \(L=L_M\asymp\log M\), fix \(K_0>0\), and put \[
r_L=1-\frac{K_0}{2L},
\qquad
q_L(m)=\lfloor r_Lm\rfloor.
\tag{6.16}\label{eq:6-10}
\] For sufficiently large \(L\), one has \(0<r_L<1\) and \(q_L(m)<m\)
whenever \(m\ge L\). For \(x\in I_m\), define the low timeout event by
\[
\operatorname{To}_{L,m}(x)
\iff
T^j(x)>2^{q_L(m)}
\quad\text{for every }0\le j\le m.
\tag{6.17}\label{eq:6-11}
\] If this event fails, the least \(0\le h\le m\) with
\(T^h(x)\le2^{q_L(m)}\) is an actual successful first-passage block.

Let \(x_0\) be the first nonendpoint landing in a shell below \(S=S_M\).
No additional prefix condition is imposed on \(x_0\). Define the
small-rank sequence recursively, writing \(x_i\in I_{m_i}\). A rank
\(m_i<L\) ends the sequence with the required target value. For
\(m_i\ge L\), the sequence ends if \(\operatorname{To}_{L,m_i}(x_i)\)
holds. Otherwise, put \(h_i=\tau_{2^{q_L(m_i)}}(x_i)\) and
\(x_{i+1}=T^{h_i}(x_i)\). Each such passage has duration at most
\(m_i\), and the next shell rank is at most \(q_L(m_i)<m_i\). Thus the
sequence ends after at most \(S+1\) blocks.

Let \(\mathcal F^{\rm low}_{M,L}\) be the set of starting values
\(n\in I_M\) whose small-rank sequence ends at a timeout, all its
preceding blocks having crossed their thresholds. Define
\(\operatorname{Fail}^{\rm to}_{M,L}
=\mathcal F^{\rm ini}_M\cup\mathcal F^{\rm hi}_M
\cup\mathcal F^{\rm low}_{M,L}\).

\subsubsection{Lemma 6.3 (timeout targets and feasible
times)}\label{lem-timeout-low-phase}

Fix \(C>1\). Uniformly for \(L\le m\le CL\), for all sufficiently large
\(L\), \[
\boxed{
\frac{\#\{x\in I_m:\operatorname{To}_{L,m}(x)\}}{2^m}
\ll_{C,K_0}m^{-3/2}2^{-\kappa_*m}.}
\tag{6.18}\label{eq:6-12}
\] Moreover, for every sufficiently large shell rank \(M\) and every
possible first-timeout landing band \(J_{2^p}\), the cumulative times at
which that band is reached lie in a finite set
\(\mathcal H^{\rm to}_{M,p}\) satisfying \[
\#\mathcal H^{\rm to}_{M,p}
\ll\sqrt{(M+2)\log(M+2)}.
\tag{6.19}\label{eq:6-13}
\]

\paragraph{Proof}\label{proof-13}

Write \(x_j=T^j(x)\), let \(b_i\) be the parity of \(x_i\), and put \[
s_j=\sum_{i<j}b_i,
\qquad
Z_j=s_j\log3-j\log2.
\] Iteration of the shortcut recurrence gives the exact product \[
x_j=x\,e^{Z_j}
\prod_{\substack{0\le i<j\\x_i\ {\rm odd}}}
\left(1+\frac1{3x_i}\right).
\tag{6.20}\label{eq:6-14}
\] On a timeout every \(x_i>Y:=2^{q_L(m)}\). The logarithm of the
product in \eqref{eq:6-14} is therefore between zero and \(m/(3Y)\).
Since \(x<2^{m+1}\) and \(x_j>2^{q_L(m)}\), every prefix satisfies \[
Z_j>-(m+1-q_L(m))\log2-\frac{m}{3Y}.
\tag{6.21}\label{eq:6-14a}
\] Integer rounding gives \[
m-q_L(m)
=\left\lceil\frac{K_0m}{2L}\right\rceil
\le\frac{CK_0}{2}+1.
\] Also \(q_L(m)\ge m-CK_0/2-1\), so \(m/(3Y)\le1\) uniformly for
sufficiently large \(L\). Thus every timeout word satisfies \(Z_j>-B\)
for every \(0\le j\le m\), with the fixed choice \[
B=\left(\frac{CK_0}{2}+2\right)\log2+1.
\] \hyperref[lem-fair-word-barrier]{Lemma A.3}, followed by the exact
parity-word bijection of \hyperref[prop-parity-code]{Proposition 2.2},
now proves \eqref{eq:6-12}.

It remains to identify the target set and its possible passage times.
Suppose the first timeout occurs at a low starting value \(x_i\). Let
\(H_i\) denote the total shortcut time from \(n\) to \(x_i\), including
the preceding large-rank blocks. The value \(x_i\) is the landing of the
preceding successful block; let \(p\) be that block's threshold rank.
The identity in \hyperref[lem-nested-passage]{Lemma 5.1} collapses the
preceding threshold chain, making \(H_i\) the direct first-passage time
of the starting value \(n\) at or below \(2^p\), with \[
x_i\in(2^{p-1},2^p].
\] The upper endpoint cannot time out, since a power of two crosses
every lower dyadic threshold by repeated halving. Hence
\(x_i\in I_{p-1}\). Since the sequence has no further blocks below rank
\(L\), and timeouts occur only below the switch, \[
L+1\le p\le S.
\] Thus the first-timeout target in the landing band \(J_{2^p}\) is \[
\mathcal C^{\rm to}_{L,p}
=\{y\in(2^{p-1},2^p)\cap\mathbb N:
      \operatorname{To}_{L,p-1}(y)\},
\qquad
\frac{|\mathcal C^{\rm to}_{L,p}|}{2^p}
\ll p^{-3/2}2^{-\kappa_*p}.
\tag{6.22}\label{eq:6-15}
\] The last estimate is \eqref{eq:6-12} with \(m=p-1\), after changing
only its fixed constant and absorbing the harmless factor between
\(2^{p-1}\) and \(2^p\).

For a fixed high entry threshold, \hyperref[lem-time-support]{Lemma 6.1}
places the cumulative high entry times in an interval of length
\(O(\sqrt{M\log(M+2)})\). The possible entry thresholds vary over only
\(O(S)\) ranks, shifting the common center by \(O(S)\). Low ranks
decrease strictly, there are at most \(S+1\) successful low stages, and
each duration is at most \(S\); hence \[
\sum_{\text{successful low stages}}h_i\le S(S+1).
\tag{6.23}\label{eq:6-16}
\] Taking the Minkowski sum enlarges the high interval by \(O(S^2)\).
Since \(S=O(\log(M+2))\), this is \(o(\sqrt{M\log M})\), proving
\eqref{eq:6-13}. \(\square\)

\subsubsection{Assembly of the shell
estimate}\label{assembly-of-the-shell-estimate}

The times \(k,\ell\) below are constructed witnessing times. They need
not be the first times below a prescribed target.

\subsubsection{Proposition 6.4 (critical shell estimate with time and
relative-height bounds)}\label{prop-rank-buffer}

Fix constants \(0<c_-\le c_+<\infty\), \(K_0>0\), and \(N>0\). Let
\(L_M\) be an integer terminal-rank sequence satisfying, eventually, \[
c_-\log(M+2)\le L_M\le c_+\log(M+2),
\] and let \(R_M\ge4\) be any prescribed real sequence. The high
parameters and switch constant may be chosen so that there are fixed
constants \(C,K\) such that, for all sufficiently large \(M\), \[
\boxed{
\frac{\#\operatorname{Fail}^{\rm str}_{M,L_M,R_M}}{2^M}
\le C\left[
\sqrt{\frac{(M+2)\log(M+2)}{L_M+1}}\,2^{-\kappa_*L_M}
+(M+2)^{-N}+R_M^{-1}
\right].}
\tag{6.24}\label{eq:6-17}
\] Outside this failure set, every \(n\in I_M\) has corresponding
shortcut and unaccelerated times \(k,\ell\) and one common value \(y\)
such that \[
T^k(n)=\operatorname{Col}^{\ell}(n)=y<2^{L_M},
\tag{6.25}\label{eq:6-17a}
\] \[
|k-c_*\log n|+
\left|\ell-\frac32c_*\log n\right|
\le K\sqrt{\log n\,\log\log n},
\tag{6.26}\label{eq:6-17b}
\] and \[
\max_{j\le k}T^j(n)\le nR_M,
\qquad
\max_{i\le\ell}\operatorname{Col}^i(n)\le nR_M.
\tag{6.27}\label{eq:6-17c}
\] The constants \(C,K\) depend only on the fixed data and not on the
detailed sequences \(L_M,R_M\); the lower bound on \(M\) also includes
the point from which the displayed bounds on \(L_M\) hold. The failure
set \(\operatorname{Fail}^{\rm str}\) is the union of
\(\operatorname{Fail}^{\rm to}_{M,L_M}\) with the initial
multiplicative-maximum exception used for \eqref{eq:6-17c}.

\paragraph{Proof}\label{proof-14}

\textbf{Estimating \(\mathcal F^{\rm ini}_M\cup\mathcal F^{\rm hi}_M\).}

Choose a fixed \(r\in(a_0,1)\) and \[
a_0<r<1,
\qquad
0<\tau<\min\{r-a_0,(1-r)/r,a_0,1\}.
\tag{6.28}\label{eq:6-18}
\] Thus \(r(1+\tau)<1\). Use \(r_{\rm hi}=r\), choose \(D_{\rm hi}\) so
that \(c_0D_{\rm hi}^2>N+5\), and then choose \(C_{\rm sw}\) large
enough that \[
C_{\rm sw}\log2>N+5,
\qquad
C_{\rm sw}\ge D_{\rm hi}^2/\tau^2,
\qquad
rC_{\rm sw}>2c_+.
\tag{6.29}\label{eq:6-18a}
\] With \(S_M=\lceil C_{\rm sw}\log(M+2)\rceil\), one has \(L_M<S_M<M\)
eventually. The final high threshold entering below the switch is still
at least \(L_M+1\), since its starting shell rank is at least \(S_M\)
and its threshold rank is at least \(rS_M-1\). The proportion of
\(\mathcal F^{\rm ini}_M\cup\mathcal F^{\rm hi}_M\) is then
\(O((M+2)^{-N})\). Indeed,
\hyperref[prop-shrinking-high-density]{Proposition 6.2}, the
direct-passage identity, \eqref{eq:6-5}, and
\eqref{eq:restricted-passage-count} bound their total proportion by \[
d_{\rm hi}(M)
+O\!\left(\sqrt{M\log M}\,M^2d_{\rm hi}(M)\right),
\] where the transported contribution is estimated as follows. For a
high target rank \(q\), let \(B_q\) be its bad landing target. Every
producing block has duration at most its starting shell rank \(m\) and
\(q+1>r_{\rm hi}m\), so the bound in \hyperref[lem-rank-loss]{Lemma 5.2}
gives \(E_{2^q}(n)<D_q:=(q+2)/r_{\rm hi}\). Take \(M\) sufficiently
large that \(D_q/2^q=(q+2)/(r_{\rm hi}2^q)\le1/3\) for every high target
rank. Thus \eqref{eq:restricted-passage-count} applies. Since
\(|B_q|\le2^qd_{\rm hi}(M)\), it gives, after division by \(2^M\), a
band proportion \(\ll\sqrt{M\log M}(2^{q-M}+D_q)d_{\rm hi}(M)
\ll\sqrt{M\log M}\,M d_{\rm hi}(M)\). Summing over at most \(M+1\)
possible ranks proves the displayed total. The exponent in
\(d_{\rm hi}(M)\) exceeds \(N+5\) by \eqref{eq:6-18a}, so the polynomial
transport factors are absorbed with room to spare.

\textbf{Estimating \(\mathcal F^{\rm low}_{M,L_M}\).}

Fix \(r_*=1/2<r_{\rm hi}\), which is permitted because
\(r_{\rm hi}>a_0>1/2\). Eventually \(r_*<r_{L_M}\). Every successful
high or low block from starting shell rank \(m\) to threshold rank \(q\)
then has duration at most \(m\) and \(q+1>r_*m\). The bound in
\hyperref[lem-rank-loss]{Lemma 5.2} therefore gives, at a first-timeout
target rank \(p\), \[
E_{2^p}(n)<\frac{p+2}{r_*}.
\] Since \(L_M\asymp\log M\) and \(S_M=C_{\rm sw}\log(M+2)+O(1)\), a
fixed \(C>1\), depending only on the fixed bounds \(c_-\) and
\(C_{\rm sw}\), satisfies \(p-1\le S_M-1\le CL_M\) eventually; for
example, any \[
C>\max\left\{1,\frac{2C_{\rm sw}}{c_-}\right\}
\] works for all sufficiently large \(M\). Thus
\hyperref[lem-timeout-low-phase]{Lemma 6.3} applies uniformly to every
timeout band \(L_M+1\le p\le S_M\). For all sufficiently large \(L_M\),
this loss satisfies the smallness condition \eqref{eq:4-7}. Apply the
restricted-time form \eqref{eq:restricted-passage-count} with target
\(\mathcal C^{\rm to}_{L_M,p}\) and time set
\(\mathcal H^{\rm to}_{M,p}\). Equations \eqref{eq:6-13} and
\eqref{eq:6-15} give \[
\frac{\#\{\text{first timeout in band }p\}}{2^M}
\ll
\sqrt{M\log M}\,(p+1)p^{-3/2}2^{-\kappa_*p}.
\] The geometric tail satisfies \[
\sum_{p=L_M+1}^{S_M}(p+1)p^{-3/2}2^{-\kappa_*p}
\ll L_M^{-1/2}2^{-\kappa_*L_M}.
\tag{6.30}\label{eq:6-19}
\] This proves the first term of \eqref{eq:6-17}. The contribution from
\(\mathcal F^{\rm ini}_M\cup\mathcal F^{\rm hi}_M\) supplies the second
term.

\textbf{Shortcut and unaccelerated time estimates.} Write \(g=1-a_0\),
and let \(H\) be the cumulative time at the last high landing, whose
threshold rank \(q_{\rm ent}\) is \(O(S_M)\). Equation \eqref{eq:6-6d}
and the geometric decay of the high blocks' starting shell ranks give \[
\left|gH-\bigl((M+1)-q_{\rm ent}\bigr)\right|
\ll\sqrt{M\log(M+2)}.
\] The remaining low part costs at most \(S_M(S_M+1)\), and an
endpoint-halving tail costs at most \(S_M\). Both are absorbed by the
same error. Since \(\log n=M\log2+O(1)\), the resulting shortcut witness
satisfies \[
k=c_*\log n+O(\sqrt{\log n\,\log\log n}).
\tag{6.31}\label{eq:6-19a}
\]

Let \(q_f\) be the final threshold rank. The small-rank sequence and the
endpoint- halving alternative give \[
L_M-K_0/2-1\le q_f\le L_M.
\tag{6.32}\label{eq:6-19b}
\] Indeed, if the final block is low, its starting shell rank is at
least \(L_M\), so \(q_f=\lfloor r_{L_M}m\rfloor\ge L_M-K_0/2-1\). A
threshold rank above \(L_M\) cannot be final, whereas a nonendpoint
landing at threshold rank \(L_M\) already has shell rank \(L_M-1\); in
the endpoint-halving case, \(q_f=L_M-1\). This accounts for every
successful terminal case. Treating every endpoint-halving step as a
one-step first passage, the complete successful chain is the direct
first passage of the starting value \(n\) to its last threshold. If
\(s\) is the number of odd shortcut steps, the exact reverse product of
Section 4 gives \[
n=\frac{2^k y}{3^s}P,
\qquad
1-\frac{q_f+2}{r_*2^{q_f}}\le P\le1.
\tag{6.33}\label{eq:6-19c}
\] Hence \(\log P=O(L_M2^{-L_M})\), while \(0\le\log y\le L_M\log2\).
Taking logarithms and using \eqref{eq:6-19a} yields \[
s-\frac{k}{2}
=\frac{gk\log2-\log n+\log y+\log P}{\log3}
=O(\sqrt{\log n\,\log\log n}).
\] Since \(\operatorname{Col}^{k+s}(n)=T^k(n)=y\), this proves the
two-sided unaccelerated-time estimate in \eqref{eq:6-17b}.

\textbf{Relative height.} It remains to establish the common
relative-height bound. For the first \(M\) parity prefixes of the
starting value \(n\), put \(F_j=3^{s_j}/2^j\).
\hyperref[lem-multiplier-maximum]{Lemma A.4} and the exact shell parity
law show that, outside a set of proportion at most \(4/R_M\), \[
\max_{0\le j\le M}F_j\le R_M/4.
\tag{6.34}\label{eq:6-19d}
\] During the first high block, the multiplicative correction in
\eqref{eq:6-14} is at most \(\exp(M/2^{\lfloor rM\rfloor+1})\le2\) for
all sufficiently large \(M\). Thus every shortcut state there is at most
\(nR_M/2\), and every intervening unaccelerated odd state is at most
twice the following shortcut state. Every later high block starts below
\(2^{\lfloor rM\rfloor}\), so the bound \(T^j(x)\le x^{1+\tau}\) from
\eqref{eq:3-8} and \(r(1+\tau)<1\) keep its shortcut states below \(n\)
and its unaccelerated states below \(2n\). Low blocks and endpoint
halving remain below \(2^{2S_M+2}=M^{O(1)}<n\) eventually. Since
\(R_M\ge4\), these estimates prove \eqref{eq:6-17c}. Adding the initial
maximum exception contributes the final term \(R_M^{-1}\) in
\eqref{eq:6-17}. \(\square\)

\subsubsection{Deductions of the main
results}\label{deductions-of-the-main-results}

\paragraph{Proof of Theorem 1.1}\label{proof-of-theorem-1.1}

For each shell \(I_M\), take the minima \[
u_M=\min_{n\in I_M}U(n),\qquad v_M=\min_{n\in I_M}R(n).
\] Both sequences tend to infinity. Put \[
w_M=\min\{u_M,\log(M+2)\},\qquad
L_M=\left\lfloor A_{\rm FP}\log_2(M\log2)+\log_2w_M\right\rfloor,
\qquad R_M=\min\{v_M,M+2\}.
\tag{6.35}\label{eq:6-arbitrary-schedule}
\] For all sufficiently large \(M\), one has \(R_M\ge4\) and
\(L_M\asymp\log M\), with fixed upper and lower constants. Moreover, for
\(n\in I_M\), \[
2^{L_M}\le (M\log2)^{A_{\rm FP}}w_M
\le(\log n)^{A_{\rm FP}}U(n),\qquad R_M\le R(n).
\] Since \(\kappa_*A_{\rm FP}=1/2\), the first term of \eqref{eq:6-17}
satisfies \[
\sqrt{\frac{(M+2)\log(M+2)}{L_M+1}}\,2^{-\kappa_*L_M}
\ll w_M^{-\kappa_*}=o(1).
\] Apply Proposition 6.4 with \(N=1\). The other two terms in its
exceptional proportion also tend to zero. Lemma 2.1 therefore shows that
the union of these exceptional sets has natural density zero. On its
complement, the target, time estimates, and both orbit bounds are
exactly those asserted in Theorem 1.1. The finitely many earlier
integers can be omitted from the density-one set. \(\square\)

\paragraph{Proof of Corollary 1.2}\label{proof-of-corollary-1.2}

Fix \(A>A_{\rm FP}\) and put \(q=\kappa_*A-1/2>0\). Choose \[
L_M=\left\lfloor A\log_2(M\log2)\right\rfloor,\qquad
R_M=(M\log2)^q,
\tag{6.36}\label{eq:6-fixed-schedule}
\] and fix \(N>q\). For sufficiently large \(M\), these sequences
satisfy the hypotheses of Proposition 6.4. For \(n\in I_M\), they give
\(2^{L_M}\le(\log n)^A\) and \(R_M\le(\log n)^q\). The first term of
\eqref{eq:6-17} is \[
O_A(M^{1/2-\kappa_*A})=O_A(M^{-q}),
\] and the other two terms have this order or smaller. Thus the
exceptional proportion on \(I_M\) is \(O_A(M^{-q})\). The quantitative
assertion of Lemma 2.1 gives \(O_A(X/(\log X)^q)\) exceptions in
\([1,X]\). The time-error constant in Proposition 6.4 depends only on
the fixed data, which here depend only on \(A\). Enlarging the
exceptional-count constant absorbs the finitely many integers below
\(n_A\). \(\square\)

\subsection{7. The cost of the orbit
bound}\label{the-cost-of-the-orbit-bound}

The exceptional count in Corollary 1.2 has a matching lower bound. This
comes from the prescribed height of the orbit, not from the difficulty
of reaching the target alone.

\subsubsection{Proposition 7.1 (sharpness of the joint exceptional
count)}\label{cor-joint-rate-sharpness}

Fix \(A>A_{\rm FP}\), put \(q=\kappa_*A-1/2\), and let \(E_A\) be the
set of integers for which the complete conclusion of Corollary 1.2
fails, with its constants \(K_A,n_A\). Then \[
\#(E_A\cap[1,X])=\Theta_A\!\left(\frac{X}{(\log X)^q}\right).
\tag{7.1}\label{eq:7-joint-order}
\]

\paragraph{Proof}\label{proof-15}

The upper bound is Corollary 1.2. For the lower bound, work on a large
shell \(I_M\) and put \[
h=\lfloor M/2\rfloor,\qquad u_M=((M+1)\log2)^q.
\] For all sufficiently large \(M\), \[
((M+1)\log2)^A<2^{M-h},\qquad
\log u_M\le\varepsilon_0h\log3,
\] where \(\varepsilon_0>0\) is defined in
\hyperref[lem-multiplier-reciprocal]{Lemma A.5}. Every shortcut step is
at least a halving, so, for \(n\in I_M\) and \(0\le j\le h\), \[
T^j(n)\ge2^{-j}n\ge2^{M-h}>(\log n)^A.
\] Thus no value below the target can be reached in the first \(h\)
steps.

For the first \(h\) parity letters, set \(F_j=3^{s_j(n)}/2^j\). If
\(\max_{j\le h}F_j>u_M\), the positive affine correction in Proposition
2.3 gives, at some \(j\le h\), \[
T^j(n)\ge nF_j>nu_M\ge n(\log n)^q.
\] Every later time reaching the target therefore violates the shortcut
orbit bound. Such an integer is in \(E_A\), regardless of the time or
unaccelerated-orbit requirements.

Since \(h\le M\), each length-\(h\) parity word occurs exactly
\(2^{M-h}\) times on \(I_M\), by Proposition 2.2. Lemma A.5 now yields
\[
\frac{\#(E_A\cap I_M)}{2^M}
\ge\frac{2}{3u_M}\left(1-\frac{K_{\max}}h\right)
\gg_A M^{-q}.
\] For an arbitrary large \(X\), choose \(M\) with
\(2^{M+1}\le X<2^{M+2}\). The complete shell \(I_M\) lies in \([1,X]\),
has more than \(X/4\) integers, and satisfies \(M\asymp\log X\).
Retaining this shell gives the required lower bound for every
sufficiently large \(X\). \(\square\)

This argument proves sharpness only for the joint conclusion with its
stated orbit bound. It gives no lower bound for descent failures when
that bound is removed, and does not establish optimality of
\(A_{\rm FP}\).

\subsection{8. Formal verification}\label{lean-formalization}

Theorem 1.1, with the shared value, both time estimates, and both orbit
bounds, is formalized in Lean 4 with Mathlib and registered as
PALOMAR-2026-08-26-000005, version 4
\hyperref[ref-palomar-v4]{{[}17{]}}, using only \(\mathtt{propext}\),
\(\mathtt{Classical.choice}\), and \(\mathtt{Quot.sound}\). The source
is archived at
\href{https://doi.org/10.5281/zenodo.23043600}{doi:10.5281/zenodo.23043600}.
The related registered fixed-exponent upper bound permits a constant
\(C>0\) in the target \(C(\log n)^A\) and uses the orbit bound
\(n(\lfloor\log_2n\rfloor+2)^q\); the registered lower bound counts
failure of the shortcut target-and-height conditions with those
normalizations. These differ from the printed formulations of Corollary
1.2 and Proposition 7.1. The supplement
\nolinkurl{formalization-supplement.md} gives the exact statements,
proof locations, and mathematical definitions used in the code.

\subsection{Research and software
disclosure}\label{research-and-software-disclosure}

OpenAI Codex assisted with mathematical exploration, Lean formalization,
and manuscript preparation. The author reviewed the AI-assisted material
and takes full responsibility for the manuscript.

\subsection{Appendix A. Finite ballot
estimates}\label{app-finite-ballot}

This appendix proves the finite-word estimate used in
\hyperref[lem-timeout-low-phase]{Lemma 6.3}. Probability notation below
denotes an exact finite product weighting of words.

\subsubsection{Lemma A.1 (centered finite
survival)}\label{lem-centered-survival}

Let \(X_1,\ldots,X_n\) be independent copies of a random variable on a
finite weighted alphabet such that \[
\mathbb EX_1=0,
\qquad |X_1|\le1,
\qquad \mathbb EX_1^2=v>0.
\] Put \(S_0=0\) and \(S_j=\sum_{i=1}^jX_i\). For every \(h\ge0\) and
integer \(n\ge1\), \[
\begin{split}
\mathbb P\{S_j\ge-h\text{ for }0\le j\le n\}
&\le\frac{h+1}{\sqrt n+h+1}
+\frac{(h+1)(\sqrt n+1)}{vn}\\
&\le\left(1+\frac2v\right)\frac{h+1}{\sqrt n}.
\end{split}
\tag{A.1}\label{eq:b-1}
\]

\paragraph{Proof}\label{proof-16}

Set \(H=\sqrt n\), and let \(\tau\) be the smaller of \(n\) and the
first index at which \(S_j<-h\) or \(S_j\ge H\). If no such index
occurs, put \(\tau=n\). The stopped value has the finite expansion \[
Y=S_\tau=\sum_{j=1}^n\mathbf1_{\{\tau\ge j\}}X_j.
\] The indicator in the \(j\)-th summand is determined by the first
\(j-1\) letters. Independence and centering therefore give
\(\mathbb EY=0\). Conditioning on the letters before the later increment
makes every cross term in \(\mathbb EY^2\) vanish, while the diagonal
terms give \[
\mathbb EY^2
=v\sum_{j=1}^n\mathbb P(\tau\ge j)
=v\mathbb E\tau.
\tag{A.2}\label{eq:b-2}
\] Bounded overshoot gives \(-h-1\le Y\le H+1\). Hence \[
0\le\mathbb E[(Y+h+1)(H+1-Y)]
=(h+1)(H+1)-v\mathbb E\tau,
\] so \(\mathbb E\tau\le(h+1)(H+1)/v\). If \(U=\{Y\ge H\}\), then
\(Y\ge-h-1\) off \(U\), and \(\mathbb EY=0\) gives \[
\mathbb P(U)\le\frac{h+1}{H+h+1}.
\] A path surviving above \(-h\) through time \(n\) either stops at the
upper boundary or has \(\tau=n\). Markov's inequality for \(\tau\)
therefore gives \[
\mathbb P(\text{survival})
\le\mathbb P(U)+\mathbb P(\tau=n)
\le\frac{h+1}{H+h+1}+\frac{\mathbb E\tau}{n},
\] which proves \eqref{eq:b-1}. \(\square\)

\subsubsection{Lemma A.2 (uniform binomial
atom)}\label{lem-binomial-atom}

For fixed \(p\in(0,1)\), there is \(C_p<\infty\) such that, for every
integer \(n\ge1\), \[
\sup_{k\in\mathbb Z}\binom nkp^k(1-p)^{n-k}\le C_pn^{-1/2},
\tag{A.3}\label{eq:b-3}
\] where masses outside \(0\le k\le n\) are zero.

\paragraph{Proof}\label{proof-17}

The ratio of consecutive positive masses is \[
\frac{n-k}{k+1}\frac p{1-p}.
\] Thus a mode may be chosen as \(k_0=\lfloor(n+1)p\rfloor\), with
\(|k_0-np|\le1\). For all sufficiently large \(n\), \(u=k_0/n\) remains
in a fixed compact subinterval of \((0,1)\). The elementary factorial
Stirling bounds give \[
\binom n{k_0}p^{k_0}(1-p)^{n-k_0}
\le\frac{C}{\sqrt{nu(1-u)}}e^{-nD(u\Vert p)}
\le C_pn^{-1/2},
\] because \(D(u\Vert p)\ge0\). Enlarge \(C_p\) for the finitely many
smaller values of \(n\). Every other atom is no larger than a mode.
\(\square\)

\subsubsection{Lemma A.3 (fair-word mass above a fixed
barrier)}\label{lem-fair-word-barrier}

For a binary word \(b_0,\ldots,b_{m-1}\), put \[
s_j=\sum_{i<j}b_i,
\qquad
Z_j=s_j\log3-j\log2.
\] For every fixed \(B>0\), there is \(C_B<\infty\) such that, for every
integer \(m\ge1\), \[
2^{-m}\#\{b:Z_j>-B\text{ for every }0\le j\le m\}
\le C_Bm^{-3/2}2^{-\kappa_*m}.
\tag{A.4}\label{eq:b-4}
\] The constant may be chosen uniformly for \(B\) in a bounded positive
interval.

\paragraph{Proof}\label{proof-18}

Give a letter \(1\) weight \(p_*\) and a letter \(0\) weight \(1-p_*\),
and write \(\mathbb P_*\) for the resulting finite product law. The
increments of \(Z\) then have mean zero, absolute value less than one,
and variance \[
v=p_*(1-p_*)(\log3)^2=\log2\log(3/2)>0.
\] The negated increments have the same properties. Put \[
\lambda=\frac{\log(p_*/(1-p_*))}{\log3}>0.
\] For every individual word, direct simplification gives \[
\frac{2^{-m}}{p_*^{s_m}(1-p_*)^{m-s_m}}
=2^{-\kappa_*m}e^{-\lambda Z_m}.
\tag{A.5}\label{eq:b-5}
\]

For \(m\ge8\), split the word into a first block of length
\(a=\lfloor m/4\rfloor\), a middle block of length \(b=m-2a\), and a
last block of length \(a\). Let \(W\) be the event on the left of
\eqref{eq:b-4}, and partition its terminal values into \[
Z_m+B\in[q,q+1),
\qquad q=0,1,2,\ldots.
\] On \(W\), the first block stays above \(-B\). On \(W\) in bin \(q\),
the reversed, negated last block has partial sums \[
Z_{m-j}-Z_m>-(q+1),
\qquad 0\le j\le a.
\] These two necessary outer-block events depend on disjoint letters.
Applying \hyperref[lem-centered-survival]{Lemma A.1} to each bounds
their product probability by \[
\frac{C(B+1)(q+2)}a.
\] After the two outer blocks are fixed, the terminal-bin condition asks
that the middle-block sum lie in an interval of length one. That sum is
\(K\log3-b\log2\), where \(K\) has the \(\operatorname{Bin}(b,p_*)\)
law. Its lattice spacing is \(\log3>1\), so the interval contains at
most one atom. \hyperref[lem-binomial-atom]{Lemma A.2} bounds the
conditional probability by \(Cb^{-1/2}\), uniformly in the outer blocks.
Since \(a\ge m/8\) and \(b\ge m/2\), \[
\mathbb P_*(W,\ Z_m+B\in[q,q+1))
\le C(B+1)(q+2)m^{-3/2}.
\tag{A.6}\label{eq:b-6}
\] The power \(m^{-3/2}\) has three square-root sources: survival of the
first outer block, survival of the reversed-negated last outer block,
and the single middle-block binomial atom. Only the two disjoint
outer-block events have been multiplied here; no independence of the
full survival and terminal events is asserted.

On bin \(q\), \(e^{-\lambda Z_m}\le e^{\lambda B}e^{-\lambda q}\).
Summing \eqref{eq:b-6} with the weights in \eqref{eq:b-5} yields \[
2^{-m}\#W
\le C(B+1)e^{\lambda B}
\left(\sum_{q\ge0}(q+2)e^{-\lambda q}\right)
m^{-3/2}2^{-\kappa_*m}.
\] The series converges, and the finitely many \(m<8\) are absorbed into
the constant. The same expression is bounded uniformly when \(B\) ranges
over a bounded positive interval. \(\square\)

This is a ballot-type estimate. General ballot estimates for
finite-variance walks are classical; see Addario-Berry and Reed
\hyperref[ref-addario-berry-reed]{{[}16{]}}. Their theorem is not a
premise here: the finite argument above supplies the precise estimate
used in Section 6.

\subsubsection{Lemma A.4 (finite multiplicative
maximum)}\label{lem-multiplier-maximum}

For fair binary words of length \(M\), put \(F_j=3^{s_j}/2^j\). For
every \(u>0\), \[
2^{-M}\#\{b:\max_{0\le j\le M}F_j>u\}\le u^{-1}.
\tag{A.7}\label{eq:b-7}
\]

\paragraph{Proof}\label{proof-19}

Given a prefix, the next multiplicative factor is \(1/2\) or \(3/2\),
whose fair average is one. Stop at the first index for which \(F_j>u\),
or at \(M\) if there is none; if \(u<1\), stop at zero. Repeatedly
replacing each pair of children by its parent in this finite word tree
shows that the stopped terminal value has mean one. It is nonnegative
everywhere and exceeds \(u\) on the crossing event. Hence
\(1\ge u\,\mathbb P(\text{crossing})\), proving \eqref{eq:b-7}.
\(\square\)

\subsubsection{Lemma A.5 (reciprocal finite multiplicative
maximum)}\label{lem-multiplier-reciprocal}

For an integer \(h\ge1\) and \(u\ge1\), let \[
A_h(u)=\left\{\max_{0\le j\le h}F_j>u\right\},
\qquad
\varepsilon_0=\frac{3/4-p_*}{2}>0,
\qquad
K_{\max}=\frac{3}{16\varepsilon_0^2}.
\] If \(\log u\le\varepsilon_0h\log3\), then \[
\frac{2}{3u}\left(1-\frac{K_{\max}}h\right)
\le2^{-h}\#A_h(u)\le\frac1u.
\tag{A.8}\label{eq:b-8}
\] For small \(h\), a negative lower bound is understood as vacuous.

\paragraph{Proof}\label{proof-20}

Stop each fair word at its first crossing of \(u\), or at \(h\) if it
does not cross. The finite-tree identity used in Lemma A.4 gives
\(\mathbb EF_\sigma=1\). At a crossing, the previous value is at most
\(u\), and only an upward multiplier can cross, so
\(u<F_\sigma\le3u/2\). Consequently \[
1\le\frac32u\,\mathbb P_{1/2}(A_h(u))
+\mathbb E_{1/2}[F_h;A_h(u)^c].
\tag{A.9}\label{eq:b-9}
\] For each individual word there is the exact change of finite word
weights \[
2^{-h}F_h
=\left(\frac34\right)^{s_h}
 \left(\frac14\right)^{h-s_h}.
\tag{A.10}\label{eq:b-10}
\] Therefore the final term in \eqref{eq:b-9} equals
\(\mathbb P_{3/4}(A_h(u)^c)\), and is at most
\(\mathbb P_{3/4}(F_h\le u)\).

Under the latter finite product weighting, \(s_h\) has mean \(3h/4\) and
variance \(3h/16\). The identity \(\log F_h=s_h\log3-h\log2\), the
definition \(p_*=\log_3 2\), and the hypothesis on \(u\) imply \[
F_h\le u
\quad\Longrightarrow\quad
s_h\le p_*h+\frac{\log u}{\log3}
\le\left(\frac34-\varepsilon_0\right)h.
\] Chebyshev's inequality bounds this probability by \(K_{\max}/h\).
Substitution in \eqref{eq:b-9} proves the lower bound; Lemma A.4 gives
the upper bound. \(\square\)

\subsection{References}\label{references}

\protect\phantomsection\label{ref-crandall}{{[}1{]}} R. E. Crandall,
\emph{On the ``3x+1'' problem}, Math. Comp. \textbf{32} (1978), no. 144,
1281--1292,
\href{https://doi.org/10.1090/S0025-5718-1978-0480321-3}{doi:10.1090/S0025-5718-1978-0480321-3}.

\protect\phantomsection\label{ref-everett}{{[}2{]}} C. J. Everett,
\emph{Iteration of the number-theoretic function \(f(2n)=n\),
\(f(2n+1)=3n+2\)}, Adv. Math. \textbf{25} (1977), no. 1, 42--45,
\href{https://doi.org/10.1016/0001-8708(77)90087-1}{doi:10.1016/0001-8708(77)90087-1}.

\protect\phantomsection\label{ref-inselmann}{{[}3{]}} M. Inselmann,
\emph{An approximation of the Collatz map and a lower bound for the
average total stopping time}, arXiv:2402.03276v3 (2024),
\href{https://doi.org/10.48550/arXiv.2402.03276}{doi:10.48550/arXiv.2402.03276}.

\protect\phantomsection\label{ref-kontorovich-lagarias}{{[}4{]}} A. V.
Kontorovich and J. C. Lagarias, \emph{Stochastic models for the \(3x+1\)
and \(5x+1\) problems and related problems}, in \emph{The Ultimate
Challenge: The \(3x+1\) Problem} (J. C. Lagarias, ed.), American
Mathematical Society, Providence, RI, 2010, pp.~131--188.

\protect\phantomsection\label{ref-korec}{{[}5{]}} I. Korec, \emph{A
density estimate for the \(3x+1\) problem}, Math. Slovaca 44 (1994), no.
1, 85--89, \href{https://dml.cz/handle/10338.dmlcz/133225}{DML-CZ
record}.

\protect\phantomsection\label{ref-krasikov-lagarias}{{[}6{]}} I.
Krasikov and J. C. Lagarias, \emph{Bounds for the \(3x+1\) problem using
difference inequalities}, Acta Arith. \textbf{109} (2003), 237--258,
\href{https://doi.org/10.4064/aa109-3-4}{doi:10.4064/aa109-3-4}.

\protect\phantomsection\label{ref-lagarias}{{[}7{]}} J. C. Lagarias,
\emph{The \(3x+1\) problem and its generalizations}, Amer. Math. Monthly
\textbf{92} (1985), no. 1, 3--23,
\href{https://doi.org/10.2307/2322189}{doi:10.2307/2322189}.

\protect\phantomsection\label{ref-lagarias-weiss}{{[}8{]}} J. C.
Lagarias and A. Weiss, \emph{The \(3x+1\) problem: two stochastic
models}, Ann. Appl. Probab. \textbf{2} (1992), no. 1, 229--261,
\href{https://doi.org/10.1214/aoap/1177005779}{doi:10.1214/aoap/1177005779}.

\protect\phantomsection\label{ref-endpoint-v1}{{[}9{]}} I. A. Shaik,
\emph{Quantitative Collatz Descent to Stretched-Logarithmic Scale in
Natural Density, with a Lean 4 Formalization}, version 2.0.2, preprint
(2026),
\href{https://doi.org/10.5281/zenodo.21851173}{doi:10.5281/zenodo.21851173}.

\protect\phantomsection\label{ref-tao}{{[}10{]}} T. Tao, \emph{Almost
all orbits of the Collatz map attain almost bounded values}, Forum Math.
Pi \textbf{10} (2022), e12,
\href{https://doi.org/10.1017/fmp.2022.8}{doi:10.1017/fmp.2022.8}.

\protect\phantomsection\label{ref-terras}{{[}11{]}} R. Terras, \emph{A
stopping time problem on the positive integers}, Acta Arith. \textbf{30}
(1976), 241--252.

\protect\phantomsection\label{ref-terras-density}{{[}12{]}} R. Terras,
\emph{On the existence of a density}, Acta Arith. \textbf{35} (1979),
101--102,
\href{https://doi.org/10.4064/aa-35-1-101-102}{doi:10.4064/aa-35-1-101-102}.

\protect\phantomsection\label{ref-wirsching}{{[}13{]}} G. J. Wirsching,
\emph{The Dynamical System Generated by the \(3n+1\) Function}, Lecture
Notes in Mathematics, vol.~1681, Springer-Verlag, Berlin, 1998,
\href{https://doi.org/10.1007/BFb0095985}{doi:10.1007/BFb0095985}.

\protect\phantomsection\label{ref-allikvere}{{[}14{]}} J. Allikvere,
\emph{Almost all Collatz orbits attain almost bounded values in natural
density}, version 2, preprint (22 July 2026),
\href{https://doi.org/10.5281/zenodo.21499244}{doi:10.5281/zenodo.21499244}.

\protect\phantomsection\label{ref-mazur}{{[}15{]}} L. Mazur,
\emph{Natural-density almost-bounded Collatz orbits in logarithmic
time}, version 2, preprint (21 July 2026),
\href{https://www.proofatlas.ai/papers/natural-density-log-time-collatz/Mazur_Natural_Density_Collatz_Orbits_in_Logarithmic_Time_v2.pdf}{public
manuscript}.

\protect\phantomsection\label{ref-addario-berry-reed}{{[}16{]}} L.
Addario-Berry and B. A. Reed, \emph{Ballot theorems for random walks
with finite variance}, arXiv:0802.2491v2 (2008),
\href{https://doi.org/10.48550/arXiv.0802.2491}{doi:10.48550/arXiv.0802.2491}.

\protect\phantomsection\label{ref-palomar-v4}{{[}17{]}} I. A. Shaik,
\emph{Polylogarithmic Descent for Almost All Collatz Orbits in Natural
Density}, Lean 4 formalization, Palomar Registry,
PALOMAR-2026-08-26-000005, version 4 (2026),
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-08-26-000005&version=4}{registry
record}.

\end{document}